\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing,arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Tetris is NP-complete with two rows},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Tetris, NP-completeness, offline Tetris, falling-block puzzles, video games, 3-Partition, rotation systems, Super Rotation System, few rows}}

\newtheorem{mainthm}{Theorem}

\newtheorem{mainprop}[mainthm]{Proposition}
\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[lemma]{Remark}

\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\Rd}[1]{\textnormal{\textsf{#1}}}
\newcommand{\pI}{\textsf{I}}
\newcommand{\pO}{\textsf{O}}
\newcommand{\pT}{\textsf{T}}
\newcommand{\pS}{\textsf{S}}
\newcommand{\pZ}{\textsf{Z}}
\newcommand{\pJ}{\textsf{J}}
\newcommand{\pL}{\textsf{L}}
\newcommand{\Ione}{\pI_1}
\newcommand{\Itwo}{\pI_2}
\newcommand{\dn}{{\downarrow}}
\newcommand{\up}{{\uparrow}}
\newcommand{\mv}[1]{\mathsf{#1}}
\newcommand{\rS}{r^*_{\mathrm S}}
\newcommand{\rC}{r^*_{\mathrm C}}
\newcommand{\Surv}{\Prob{T-Survive}}
\newcommand{\Clear}{\Prob{T-Clear}}
\newcommand{\ClearAny}{\Prob{T-Clear-Any}}
\newcommand{\ClearPre}{\Prob{T-Clear-Prefix}}
\newcommand{\PermTwo}{\mathrm{PERM}_2}

\definecolor{fillc}{gray}{0.62}
\definecolor{cI}{RGB}{170,230,240}
\definecolor{cO}{RGB}{250,235,150}
\definecolor{cT}{RGB}{215,185,240}
\definecolor{cS}{RGB}{185,235,175}
\definecolor{cZ}{RGB}{245,180,180}
\definecolor{cJ}{RGB}{175,200,245}

\newcommand{\WallsA}{\fill[fillc] (0,0) rectangle (1,2) (1,1) rectangle (2,2) (4,1) rectangle (11,2) (15,0) rectangle (16,2);}
\newcommand{\WallsB}{\fill[fillc] (0,0) rectangle (1,2) (1,1) rectangle (9,2) (11,0) rectangle (12,1) (13,1) rectangle (14,2) (14,0) rectangle (15,2);}
\newcommand{\WallsC}{\fill[fillc] (0,0) rectangle (1,2) (1,1) rectangle (2,2) (8,0) rectangle (9,1) (10,0) rectangle (11,2);}
\newcommand{\Grid}[1]{\draw[gray!60,line width=0.15pt] (0,0) grid (#1,2); \draw[line width=0.6pt] (0,0) rectangle (#1,2);}
\newcommand{\Sky}[1]{\draw[gray!45,line width=0.15pt,densely dotted] (0,2) grid (#1,4);}
\newcommand{\ColNums}[1]{\foreach \c in {0,...,#1} \node[below,font=\tiny,inner sep=1pt] at (\c+0.5,0) {\c};}

\title{Tetris is NP-complete with two rows}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{December 2, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24767732}{DOI 10.5281/zenodo.24767732}}}

\begin{document}
\maketitle

\begin{abstract}
Asif, Coulombe, Demaine, Demaine, Hesterberg, Lynch and Singhal proved that offline Tetris, with the initial board and the whole piece sequence given in advance, is $\NP$-complete with four rows and solvable in linear time with one row, and conjectured that it is $\NP$-complete with two rows. We prove the conjecture for four rotation models: \Rd{ROT-INST}, the instantaneous rotation model of Breukelaar, Demaine, Hohenberger, Hoogeboom, Kosters and Liben-Nowell; Guideline SRS, the Super Rotation System of current Tetris games with its standard kick tables; \Rd{ROT-BOX}, the Tetris rotation model of Breukelaar et al.; and \Rd{ROT-MIN}, a member of the class of reasonable rotation models of Asif et al.\ that turns pieces only far from filled cells. Under each of them, surviving the sequence, clearing the board and two variants of clearing are $\NP$-complete in the strong sense on $2$-row boards with no full and no empty row, so, unless $\PP=\NP$, the row threshold is $r^*=2$ for survival and for clearing. All three reductions are from 3-Partition, with one bucket per number, one window of the sequence per bin, and a lock that keeps rows from clearing until the last piece. On two rows the order of a bucket's pieces must come from how pieces move. Under \Rd{ROT-INST} an $\pI$ reaches a roofed tunnel only by dropping through a $2\times4$ mouth, and the first $\pI$ covers the cell that the opening $\pS$ needs for its last turn. Under Guideline SRS an $\pI$ kicks into the tunnel only after a $\pZ$ in the mouth has made an earlier kick test fail, so the opener enables the fillers. When pieces only shift and drop, flat $\pZ$ pieces in a chain fill from left to right, because a $\pZ$ cannot enter its slot once both its neighbours are in place. We show that on $2$-row boards \Rd{ROT-BOX} and \Rd{ROT-MIN} have exactly the lock placements inside the board that shifts and drops alone reach. Whether two rows are $\NP$-hard uniformly for every member of the reasonable class remains open; we describe an obstruction to uniform window constructions without row clears, and our earlier three-row result gives $r^*\in\{2,3\}$ for every member.
\end{abstract}

\section{Introduction}\label{sec:intro}

Breukelaar, Demaine, Hohenberger, Hoogeboom, Kosters and Liben-Nowell (BDH below) introduced \emph{offline} Tetris, in which the initial board and the finite sequence of tetrominoes are known in advance and the player may shift and turn the falling piece any number of times before it drops by one row, and proved that several of its objectives are $\NP$-complete \cite{bdh04}. Asif, Coulombe, Demaine, Demaine, Hesterberg, Lynch and Singhal (ACD below) asked how small the board can be \cite{acd20}. In \emph{$r$-row Tetris} the board has exactly $r$ rows and any number of columns, and the board and the sequence are part of the input. ACD proved that surviving the sequence and clearing the board are $\NP$-complete for $r\ge4$ and solvable in linear time for $r=1$ \cite[Thm.~5.1, Prop.~3.1]{acd20}, and wrote: ``We conjecture that $r^*=2$, i.e., that 2-row Tetris is NP-complete'' \cite[\S8, p.~22]{acd20}, where $r^*$ is the least number of rows at which the problems become $\NP$-complete. In earlier work we proved that $3$-row Tetris is $\NP$-hard under every rotation model in which a turn cannot make a piece jump between components of the empty space, and $\NP$-complete for every member of ACD's class of reasonable rotation models and for the three concrete models below \cite[Thm.~1]{pei26}. So $r^*\in\{2,3\}$ under each of these models, and for rows only ACD's conjecture remained.

\paragraph{Results.} Rotation models decide what is possible on narrow boards. We use the models of \cite{pei26} (Section~\ref{sec:rot}): ACD's class \Rd{ROT-REAS} of reasonable rotation models, in which a turn cannot make a piece jump between components of the empty space and a piece other than the $\pI$ cannot squeeze through a single-cell choke \cite[\S2, p.~3]{acd20}; the instantaneous rotation model of BDH (\Rd{ROT-INST}), a member of the class; and the Tetris rotation model of BDH (\Rd{ROT-BOX}) and the Super Rotation System of the Tetris Guideline (\Rd{ROT-SRS}), which are not members \cite[Remark~2.3]{pei26}. We add \Rd{ROT-MIN}, the restriction of \Rd{ROT-INST} that refuses every turn near a filled cell or a wall; it is a member of the class (Lemma~\ref{lem:rotmin}). The problems \Surv{} and \Clear{} and two variants of clearing are defined in Section~\ref{sec:problems}.

\begin{mainthm}[instantaneous rotation]\label{thm:A}
Consider $2$-row Tetris in the model of Section~\ref{sec:model} with the rotation model \Rd{ROT-INST}. The problems \Surv, \Clear, \ClearAny{} and \ClearPre{} are $\NP$-complete in the strong sense, already on boards with no full row and no empty row and with sequences that consist of pieces $\pS$, $\pI$, $\pO$ followed by a single $\pT$.
\end{mainthm}

\begin{mainthm}[Super Rotation System]\label{thm:B}
The same holds with the rotation model \Rd{ROT-SRS}, the Guideline Super Rotation System with the kick tables of \cite[Tables~1--2]{bdh26}, in place of \Rd{ROT-INST}, with sequences that consist of pieces $\pZ$, $\pI$, $\pO$ followed by a single $\pT$.
\end{mainthm}

\begin{mainthm}[shifts and drops]\label{thm:C}
Consider $2$-row Tetris in the model of Section~\ref{sec:model} with any rotation model whose lock placements in rows $1$ and $2$ are, on every $2$-row board, exactly those reachable from a start state of free orientation with the moves $\mv L$, $\mv R$ and $\mv D$ alone. This includes \Rd{ROT-BOX} (Proposition~\ref{prop:box}) and \Rd{ROT-MIN} (Lemma~\ref{lem:rotmin}). The problems \Surv, \Clear, \ClearAny{} and \ClearPre{} are $\NP$-complete in the strong sense, already on boards with no full row and no empty row and with sequences that consist of pieces $\pT$, $\pZ$, $\pJ$ followed by a single $\pO$. The same instances work under \Rd{ROT-INST}.
\end{mainthm}

\begin{mainprop}[\Rd{ROT-BOX} on two rows]\label{prop:box}
On every $2$-row board and for every piece, the lock placements in rows $1$ and $2$ under \Rd{ROT-BOX} are exactly those reachable from a start state of free orientation with the moves $\mv L$, $\mv R$ and $\mv D$ alone.
\end{mainprop}

There is one threshold per problem and rotation model: $\rS$ ($\rC$) is the least $r$ for which $r$-row \Surv{} (\Clear) is $\NP$-complete. Lower bounds assume $\PP\ne\NP$.

\begin{maincor}\label{cor:thresholds}
$\rS=\rC=2$ under each of \Rd{ROT-INST}, \Rd{ROT-SRS}, \Rd{ROT-BOX} and \Rd{ROT-MIN}. So ACD's conjecture $r^*=2$ holds for these four rotation models.
\end{maincor}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lcccl@{}}
\toprule
rotation model & $r^*$, ACD & $r^*$, \cite{pei26} & $r^*$, here & two-row Tetris\\
\midrule
\Rd{ROT-INST} (a member) & $[2,4]$ & $[2,3]$ & $2$ & $\NP$-complete (Theorems~\ref{thm:A}, \ref{thm:C})\\
\Rd{ROT-MIN} (a member) & $[2,4]$ & $[2,3]$ & $2$ & $\NP$-complete (Theorem~\ref{thm:C})\\
\Rd{ROT-SRS} & $\ge2$ & $[2,3]$ & $2$ & $\NP$-complete (Theorem~\ref{thm:B})\\
\Rd{ROT-BOX} & $\ge2$ & $[2,3]$ & $2$ & $\NP$-complete (Theorem~\ref{thm:C}, Proposition~\ref{prop:box})\\
every member of \Rd{ROT-REAS} & $[2,4]$ & $[2,3]$ & $[2,3]$ & open uniformly (Section~\ref{sec:class})\\
\bottomrule
\end{tabular}
\caption{Bounds on the row threshold, for survival and for clearing alike, assuming $\PP\ne\NP$. ACD's upper bound is stated for the class \Rd{ROT-REAS}; for the two non-members only their lower bound applies as stated \cite[\S2.3]{pei26}. The last row holds for each member separately; whether $r^*=2$ for every member is open.}\label{tab:bounds}
\end{table}

\paragraph{Why this matters.} Theorems~\ref{thm:A}--\ref{thm:C} are, to our knowledge, the first $\NP$-hardness results for Tetris with tetrominoes on two rows. With Corollary~\ref{cor:thresholds} they settle ACD's conjecture for both rotation models of BDH, for the rotation system of current Tetris games, and for \Rd{ROT-MIN}, a member of ACD's class. Since one row is solvable in linear time under every rotation model, two rows is the least possible. Yes-instances of 3-Partition map to instances on which some play clears the board with the last piece, and no-instances to instances on which no play survives, so the survival and the clearing thresholds move together. On three rows one construction works under every rotation model without jumps \cite{pei26}. On two rows we need three constructions, each tied to how its models move pieces (Section~\ref{sec:scope}), and we know of none that works for every member of \Rd{ROT-REAS} at once; Section~\ref{sec:class} explains why window constructions without row clears cannot give such a uniform proof.

\paragraph{The idea.} All three reductions follow the window scheme of \cite{pei26}. Each number $a$ of a 3-Partition instance becomes a bucket whose fill uses one opener, $a$ fillers and one or two closers, in this order; each bin becomes a window of the sequence with three openers, $T$ fillers and the closers of three buckets; and a lock that only the last piece fits keeps rows from clearing. Counting then forces the three buckets opened in a window to take exactly $T$ fillers (Proposition~\ref{prop:scheme}). On three rows the shape of a bucket alone forces its opener first and its closer last. On two rows every locked piece other than a horizontal $\pI$ covers both rows, a tunnel under a roof is one cell high and holds only horizontal $\pI$'s, and the order of a bucket's pieces has to come from how the rotation model moves pieces.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item Under \Rd{ROT-INST} no turn produces a horizontal $\pI$ in row~$1$, so an $\pI$ enters row~$1$ only by dropping through four free columns, the \emph{mouth}, and then slides along the tunnel. The opener $\pS$ reaches its slot at the far end only by a last turn through the cell that the first $\pI$ covers (Figure~\ref{fig:A}).
\item Under SRS an $\pI$ kicks into row~$1$ through narrow openings, so a mouth cannot keep it out. Instead the opener $\pZ$, placed in the mouth, blocks a kick test that would otherwise succeed, and only then does a later test drop an $\pI$ into the tunnel (Figure~\ref{fig:B}). Kick tests are tried in a fixed order, so filling a cell can make a move possible; without kicks this never happens.
\item If pieces only shift and drop, as under \Rd{ROT-BOX} and \Rd{ROT-MIN} on two rows, the fillers are flat $\pZ$'s in a chain, each resting partly under the next. A $\pZ$ whose two neighbours are both in place cannot enter its slot, so the chain fills from left to right, after an opener $\pT$ that slides under a roof at the far end and before a closer $\pJ$ (Figure~\ref{fig:C}).
\end{itemize}

\paragraph{Credits.} The offline model, the instantaneous and the Tetris rotation models with their centres and boxes, and the reduction from 3-Partition with buckets are due to BDH \cite{bdh04}. The row thresholds, the conjecture, the class of reasonable rotation models, partial lock out, and the T-shaped and O-shaped locks are ACD's \cite{acd20}; our locks are their T-lock and O-lock \cite[\S5, p.~15]{acd20}, here occupying both rows. The SRS shapes and kick tables are those of the MIT Hardness Group, Brunner, Demaine, Hendrickson and Li \cite[Tables~1--2]{bdh26}, whose hardness proofs also rest on SRS kicks \cite[p.~2]{bdh26}. 3-Partition is strongly $\NP$-complete by Garey and Johnson \cite[SP15]{gj79}; we use the form of \cite[Def.~4.2]{acd20} without its bounds on the numbers. The window scheme and its counting argument are from our three-row paper \cite{pei26}. New here are the three bucket families, the reduction of \Rd{ROT-BOX} to shifts and drops on two rows, and \Rd{ROT-MIN}.

\paragraph{Related and concurrent work.} ACD proved hardness on two rows for pieces of unbounded size: $2$-row Tetris with $O(n)$-cell pieces on an empty board is $\NP$-complete \cite[Thm.~6.3]{acd20}. Our results are the first on two rows for tetrominoes, not for falling-block games in general. Later complexity results consider unbounded boards, with few piece types \cite{mdh24} or a single piece type \cite{bdh26}. In concurrent work, Ishibashi, Yoshinaka and Shinohara prove that Tetris survival is $\NP$-complete with only $\pO$ pieces \cite{iys26}; their board is unbounded.

\paragraph{Organization.} Section~\ref{sec:model} gives the model and Section~\ref{sec:scheme} the reduction scheme shared by the three theorems. Sections~\ref{sec:A}, \ref{sec:B} and~\ref{sec:C} prove Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C}; Section~\ref{sec:C} also proves Proposition~\ref{prop:box} and Corollary~\ref{cor:thresholds}. Section~\ref{sec:scope} discusses the scope of each construction and the class, Section~\ref{sec:open} lists open problems, and Appendix~\ref{app:checks} reports the computer checks, none of which the proofs use.

\section{The model}\label{sec:model}

We use ACD's model \cite[\S2]{acd20}, which extends that of BDH \cite[\S2]{bdh04}, in the formalization of \cite[\S2]{pei26}, and name each modelling choice.

\subsection{Board, pieces and moves}\label{sec:board}

\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Board} (\Rd{TB($c$,$r$)}). Columns $1,\dots,c$ from left to right, rows $1,\dots,r$ from bottom to top; each cell is \emph{filled} or \emph{unfilled}, and $B$ is the set of filled cells. Cells are written $(x,y)$ with $x$ the column. Columns $0$ and $c+1$ and row $0$ are walls and count as filled. Above row $r$ the columns $1,\dots,c$ are open without bound (\Rd{ABOVE-$\infty$}).
\item \emph{Pieces and sequence} (\Rd{PIECES-7}, \Rd{SEQ-FREE}). The seven tetrominoes $\pI,\pO,\pT,\pS,\pZ,\pJ,\pL$; the sequence $p_1,\dots,p_n$ is an arbitrary list given in advance. A \emph{state} of a piece is its orientation and position, as the rotation model records them, and determines its four cells.
\item \emph{Entry} (\Rd{ENTRY-ABOVE}). Each piece starts in a state of the player's choice, orientation included, with its cells in columns $1,\dots,c$ and wholly above row $r$.
\item \emph{Moves} (\Rd{AG-$\infty$}, \Rd{LOCK-DROP}). $\mv L$, $\mv R$ (one column), $\mv D$ (one row down), and turns $\mv{CW}$, $\mv{CCW}$ as defined by the rotation model, any number between two $\mv D$'s. A translation is legal if every new cell is in columns $1,\dots,c$, in a row $\ge1$, and unfilled. When $\mv D$ is not legal the piece \emph{locks}. The \emph{lock placements} of a piece are the cell sets of the states reachable from the entry in which $\mv D$ is not legal. There is no hard drop and no hold.
\item \emph{Loss} (\Rd{LOSS-PLO}, partial lock out). If a locked piece has a cell above row $r$, the player loses at once, before any row clears \cite[\S2]{acd20}.
\item \emph{Row clears} (\Rd{CLEAR-NAIVE}). After a lock without loss, every full row is removed and every remaining filled cell moves down by the number of removed rows below it.
\end{itemize}
A \emph{play of pieces $1,\dots,t$} places each of them at one of its lock placements on the board left by the previous one, without loss.

\subsection{Rotation models}\label{sec:rot}

A rotation model decides, for every board, state and direction, whether a turn is legal and which state it produces. BDH require \cite[\S2, p.~6]{bdh04}: (1) a legal turn changes the orientation by a quarter turn in the given direction and may change the position, and an illegal turn changes nothing; (2) legality depends only on a neighbourhood of the piece of bounded size; (3) if that neighbourhood is unfilled, the turn is legal; (4) a legal turn never puts the piece on a filled cell; and (5) no jump and no squeeze.

Let $U(B)$ be the \emph{unfilled space}: the cells of columns $1,\dots,c$ in rows $\ge1$ that are not in $B$, the cells above row $r$ included. A cell $q\in U(B)$ is a \emph{choke} if its two horizontal neighbours, or its two vertical neighbours, are filled (walls included), and $q$ is a cut cell of its $4$-connected component of $U(B)$. A \emph{sealed side} of $q$ is a component of $U(B)\setminus\{q\}$ that contains no cell above row $r$. A rotation model is a member of \Rd{ROT-REAS} \cite[Def.~2.1]{pei26} if (i) it satisfies conditions (1)--(4) of BDH, its turns are computable in polynomial time, and a legal turn moves the position of the piece by at most a constant number of cells (\emph{bounded displacement}); (ii) (\emph{no jump}) for every legal turn $P\to P'$, the states $P$ and $P'$ lie in one component of $U(B)$; and (iii) (\emph{no squeeze}) for every board, choke $q$ and sealed side $S$ of $q$, no state of a piece other than $\pI$ that is reachable from the entry has a cell in $S$ outside the column of $q$ (if the horizontal neighbours of $q$ are filled) or outside the row of $q$ (if its vertical neighbours are filled). A member may refuse every turn near a filled cell, so a completeness argument for the whole class may use only start orientations, translations and drops, and a soundness argument only (ii) and (iii).

\paragraph{Concrete models.} \Rd{ROT-INST} is the \emph{instantaneous} rotation model of BDH \cite[\S2, p.~6, Figs.~1--2]{bdh04}. The states of a piece are numbered $0,1,2,3$ by clockwise quarter turns from BDH's base orientation (in which $\pS$ and $\pZ$ are vertical, the $\pI$ is horizontal and the $\pT$ points down). Each piece has a \emph{centre}, one of its cells: for $\pJ$ and $\pL$ the middle of the long side; for $\pT$ the middle of the bar; for $\pS$ and $\pZ$, in state $0$, the cell of the right column in the middle row; for $\pI$, in state $0$, the second cell from the left; the $\pO$ turns into itself. A turn rotates the piece by a quarter turn about its centre, which stays fixed, and fails if a new cell is filled or outside the board. So state $o$ is state $0$ turned $o$ times about the centre; for example, the two vertical states of an $\pS$ cover the same cells, with the centre in the right column (state~$0$) or in the left column (state~$2$). \Rd{ROT-BOX} is the \emph{Tetris rotation model} of BDH \cite[\S6.4, Fig.~12]{bdh04}: each piece type has a $k\times k$ box ($k=2$ for $\pO$, $4$ for $\pI$, $3$ otherwise); in each orientation the piece's bounding box is centred in it, shifted left and up when the centring is not aligned with the grid; a turn keeps the box, replaces the shape by its quarter-turned version, and fails if a new cell is filled or outside.

\Rd{ROT-SRS} is the Super Rotation System of the Tetris Guideline, with the shapes and kick tables of \cite[Tables~1--2]{bdh26}. Each piece lies in a $k\times k$ box as above, with bottom-left cell $(x_0,y_0)$; its states are $0$, $\mathsf R$, $2$, $\mathsf L$ in clockwise order, and a clockwise turn rotates the contents of the box. In state $0$ the $\pI$ is the second row from the top of its $4\times4$ box, so it lies in row $y_0+2$, columns $x_0,\dots,x_0+3$; state $2$ lies in row $y_0+1$; state $\mathsf R$ lies in column $x_0+2$ and state $\mathsf L$ in column $x_0+1$, rows $y_0,\dots,y_0+3$. The $\pZ$ in state $0$ is \texttt{\#\#.}/\texttt{.\#\#}/\texttt{...} (rows of the $3\times3$ box from the top), in state $2$ it is \texttt{...}/\texttt{\#\#.}/\texttt{.\#\#}, and in state $\mathsf L$ it is \texttt{.\#.}/\texttt{\#\#.}/\texttt{\#..}. A turn $o\to o'$ tries five translations of the box with the rotated shape, the \emph{tests}, in a fixed order, and takes the first legal one; if none is legal, nothing changes. Table~\ref{tab:kicks} lists the tests we use. The $\pO$ never moves.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lccccc@{}}
\toprule
turn & test 1 & test 2 & test 3 & test 4 & test 5\\
\midrule
$\pI$: $\mathsf R\to0$ & $(0,0)$ & $(+2,0)$ & $(-1,0)$ & $(+2,+1)$ & $(-1,-2)$\\
$\pI$: $\mathsf L\to0$ & $(0,0)$ & $(+1,0)$ & $(-2,0)$ & $(+1,-2)$ & $(-2,+1)$\\
$\pI$: $\mathsf R\to2$ and $0\to\mathsf L$ & $(0,0)$ & $(-1,0)$ & $(+2,0)$ & $(-1,+2)$ & $(+2,-1)$\\
$\pI$: $\mathsf L\to2$ & $(0,0)$ & $(-2,0)$ & $(+1,0)$ & $(-2,-1)$ & $(+1,+2)$\\
$\pJ,\pL,\pS,\pT,\pZ$: $\mathsf L\to2$ & $(0,0)$ & $(-1,0)$ & $(-1,-1)$ & $(0,+2)$ & $(-1,+2)$\\
\bottomrule
\end{tabular}
\caption{The SRS kick tests used in Section~\ref{sec:B}, from \cite[Tables~1--2]{bdh26}; $x$ points right and $y$ up. The four rows for the $\pI$ are all its turns into the horizontal states $0$ and $2$. The turns $\mathsf R\to0$, $0\to\mathsf L$ and $\mathsf L\to2$ are counterclockwise; $\mathsf L\to0$ and $\mathsf R\to2$ are clockwise.}\label{tab:kicks}
\end{table}

\Rd{ROT-MIN} is \Rd{ROT-INST} with one more condition: a turn is legal only if every cell at distance at most $10$ in each coordinate from a cell of the piece, before or after the turn, lies in $U(B)$ (so it is neither filled nor a wall).

\begin{lemma}[\cite{pei26}, Lemma~2.2 and Remark~2.3]\label{lem:models}
\Rd{ROT-INST}, \Rd{ROT-BOX} and \Rd{ROT-SRS} satisfy conditions (1)--(4) of BDH, are computable in constant time per turn, have bounded displacement, and satisfy the no-jump condition. \Rd{ROT-INST} is a member of \Rd{ROT-REAS}; \Rd{ROT-BOX} and \Rd{ROT-SRS} are not.
\end{lemma}

\begin{lemma}[\Rd{ROT-MIN}]\label{lem:rotmin}
\Rd{ROT-MIN} is a member of \Rd{ROT-REAS}. On every $2$-row board its lock placements are exactly the lock placements reachable from a start state of free orientation with the moves $\mv L$, $\mv R$ and $\mv D$ alone.
\end{lemma}

\begin{proof}
Here the floor and the walls count as filled. Conditions (1) and (4) of BDH, polynomial time and bounded displacement ($0$) hold as for \Rd{ROT-INST}. A turn keeps the centre, a cell of the piece, and every cell of a piece lies within distance $2$ of its centre in each coordinate; so legality is decided by the cells within distance $12$ of the piece before the turn, a neighbourhood of bounded size, and the turn is legal when that neighbourhood is unfilled, which gives conditions (2) and (3). A \Rd{ROT-MIN} turn is the \Rd{ROT-INST} turn about the same centre, allowed under stricter conditions, and translations are the same; so every legal \Rd{ROT-MIN} move is a legal \Rd{ROT-INST} move, and with the same start states every state reachable under \Rd{ROT-MIN} is reachable under \Rd{ROT-INST}. \Rd{ROT-INST} satisfies the no-jump and the no-squeeze conditions (Lemma~\ref{lem:models}), so \Rd{ROT-MIN} does too. On a $2$-row board the floor is row $0$, so a legal turn needs every cell of the piece, before and after it, in a row $\ge11$, wholly above row $2$; the state after the last turn of a path is therefore a start state, and the rest of the path uses $\mv L$, $\mv R$ and $\mv D$ only. Conversely these moves are legal under \Rd{ROT-MIN} whenever their new cells are unfilled.
\end{proof}

\Rd{ROT-MIN} shows that on two rows a proof for every member of the class must in particular handle shifts and drops alone.

\subsection{Decision problems and thresholds}\label{sec:problems}

The input is $c$, $r$, the board ($cr$ cells) and the sequence; its size is $cr+n$. Boards have no full row (\Rd{WF-ASIF}); BDH also forbid an empty row below a filled cell \cite[\S2, p.~5]{bdh04} (\Rd{WF-BDH}), and our boards have no empty row at all.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \Surv: is there a play of all $n$ pieces?
\item \Clear: is there a play of all $n$ pieces after which the board is empty?
\item \ClearAny: is there a play of all $n$ pieces such that the board is empty after some piece $t\ge1$?
\item \ClearPre: is there $t\ge1$ and a play of pieces $1,\dots,t$ after which the board is empty?
\end{itemize}
In \emph{$r$-row Tetris} $r$ is fixed and $c$ and the sequence are part of the input. For a rotation model, $\rS$ ($\rC$) is the least $r$ such that $r$-row \Surv{} (\Clear) is $\NP$-complete. On one row only a horizontal $\pI$ fits, and each of its lock placements is reached by a straight drop under every rotation model, so $1$-row Tetris is solvable in linear time under every rotation model \cite[Prop.~3.1]{acd20}.

\begin{proposition}[\cite{pei26}, Proposition~2.4]\label{prop:np}
If the rotation model satisfies conditions (1)--(4) of BDH, its turns are computable in polynomial time, and it has bounded displacement, then \Surv, \Clear, \ClearAny{} and \ClearPre{} are in $\NP$.
\end{proposition}

\subsection{Two rows}\label{sec:two}

From now on $r=2$. The rows are row $1$ (bottom) and row $2$ (top), and the \emph{sky} is the region above row $2$; every unfilled cell of row $2$ has the sky above it. Under \Rd{LOSS-PLO} a lock placement that does not lose lies in rows $1$ and $2$. Such a placement is a horizontal $\pI$ in row $1$ (an $\Ione$) or in row $2$ (an $\Itwo$), or a piece with cells in both rows: an $\pO$, a $\pT$ pointing up or down ($\pT\up$ is \texttt{.\#.}/\texttt{\#\#\#} and $\pT\dn$ is \texttt{\#\#\#}/\texttt{.\#.}, top row first), $\pJ\up$ (\texttt{\#..}/\texttt{\#\#\#}), $\pJ\dn$ (\texttt{\#\#\#}/\texttt{..\#}), $\pL\up$ (\texttt{..\#}/\texttt{\#\#\#}), $\pL\dn$ (\texttt{\#\#\#}/\texttt{\#..}), an $\pS$ (\texttt{.\#\#}/\texttt{\#\#.}) or a $\pZ$ (\texttt{\#\#.}/\texttt{.\#\#}). Every row-$1$ cell of a piece of the last kind lies within two columns of one of its row-$2$ cells. A \emph{placement} is a set of four cells of rows $1$--$2$ of one of these shapes; it is \emph{on} a board if its cells are unfilled.

\begin{lemma}[separation]\label{lem:sep}
Let columns $x<x'$ be filled in rows $1$ and $2$. A state of a piece with a cell in rows $1$--$2$ strictly between them has all its cells of rows $1$--$2$ strictly between them.
\end{lemma}

\begin{proof}
A connected set with cells in rows $\le2$ on both sides of a column filled in rows $1$ and $2$ must pass through row $3$ above that column, so it has at least five cells.
\end{proof}

\begin{lemma}[\cite{pei26}, Lemma~5.2 and its proof]\label{lem:sky}
Under a rotation model with the no-jump condition, every state reachable from the entry lies in the component of $U(B)$ that contains the sky.
\end{lemma}

\section{The reduction scheme}\label{sec:scheme}

\paragraph{3-Partition.} Given positive integers $a_1,\dots,a_{3s}$ and $T$ with $\sum_ia_i=sT$, can $\{1,\dots,3s\}$ be partitioned into $s$ triples whose numbers each sum to $T$? This problem is $\NP$-complete in the strong sense \cite[SP15]{gj79}, \cite[Thm.~1]{bdh04}, so it stays $\NP$-hard with the numbers in unary. ACD's Definition~4.2 \cite[pp.~5--6]{acd20} also requires $T/4<a_i<T/2$; we do not use these bounds, but we use $a_i\ge1$.

Each of our instances $G(P)$, for $P=(a_1,\dots,a_{3s};T)$, has a board that consists, from left to right, of a filled column, buckets $B(a_1),\dots,B(a_{3s})$, each followed by a filled column, and a \emph{lock} at the right edge. Columns inside a bucket are numbered locally from $1$, and column $0$ is the filled column before it. The sequence is
\[
(\mathsf X^3\,\mathsf F^T\,\mathsf Y^{3k})^s\ \ \ell
\]
for piece letters $\mathsf X$ (the \emph{opener}), $\mathsf F$ (the \emph{filler}), $\mathsf Y$ (the \emph{closer}) and $\ell$ (the \emph{lock piece}), with $\ell$ different from the other three, and a fixed $k\in\{1,2\}$. Its blocks $\mathsf X^3\mathsf F^T\mathsf Y^{3k}$ are the \emph{windows}. We use the following conditions.
\begin{enumerate}[label=(G\arabic*),leftmargin=*,itemsep=1pt]
\item\label{G1} $G(P)$ is computable in time polynomial in $sT$, and its board has no full row and no empty row.
\item\label{G2} The lock has an unfilled cell in each row. Every placement on the board that has a cell in the lock is a placement of $\ell$ that covers the whole lock.
\item\label{G3} The pieces before $\ell$ have the total area of the unfilled cells of the buckets.
\item\label{G4} (\emph{Completeness}.) If $P$ is a yes-instance, some play places all pieces and leaves the board empty after $\ell$.
\item\label{G5} (\emph{Soundness}.) In every play that places all pieces before $\ell$, each bucket $B(a_i)$ receives exactly one $\mathsf X$, exactly $a_i$ pieces $\mathsf F$ and exactly $k$ pieces $\mathsf Y$; its $\mathsf X$ is placed before each of its $\mathsf F$'s, and each of its $\mathsf F$'s before each of its $\mathsf Y$'s.
\end{enumerate}

\begin{lemma}[exact fill]\label{lem:exactfill}
Assume \ref{G2} and \ref{G3}. In every play that places all pieces before $\ell$, no row clears before $\ell$, and the pieces before $\ell$ tile the buckets exactly: each lies inside one bucket, and every unfilled cell of every bucket is covered.
\end{lemma}

\begin{proof}
Before $\ell$, no placed piece has a cell in the lock \ref{G2}, so every row keeps an unfilled cell of the lock, no row is full, and no row clears. A placed piece lies in rows $1$--$2$ and outside the lock, and the buckets and the lock are separated by columns filled in both rows, so by Lemma~\ref{lem:sep} it lies inside one bucket. The pieces before $\ell$ are disjoint and have the total area of the buckets \ref{G3}, so they cover them.
\end{proof}

\begin{proposition}[reduction scheme]\label{prop:scheme}
If $P\mapsto G(P)$ satisfies \ref{G1}--\ref{G5} under a rotation model, it reduces 3-Partition with numbers in unary to each of \Surv, \Clear, \ClearAny{} and \ClearPre{} on $2$-row boards with no full and no empty row. So these problems are $\NP$-hard in the strong sense under that rotation model.
\end{proposition}

\begin{proof}
By \ref{G1} the map is polynomial in the unary size of $P$. If $P$ is a yes-instance, \ref{G4} gives a play of all pieces that ends with an empty board, a yes-witness for all four problems. Conversely, let $G(P)$ be a yes-instance of one of them. The initial board has filled cells, which disappear only through row clears, and until $\ell$ is placed every row keeps an unfilled lock cell \ref{G2}. So the board can be empty only after $\ell$, the last piece, and in all four cases the witnessing play places every piece before $\ell$. Lemma~\ref{lem:exactfill} and \ref{G5} apply to it.

For $j=0,\dots,s$ let $W_j$ be the set of buckets that have received their $\mathsf X$ by the end of window $j$; as each bucket receives exactly one $\mathsf X$, $|W_j|=3j$. After window $j$, exactly $3jk$ pieces $\mathsf Y$ have been placed, all in buckets, and each bucket receives exactly $k$ of them, so at least $3j$ buckets contain a $\mathsf Y$. A bucket that contains a $\mathsf Y$ has received all its $\mathsf F$'s, and, since $a_i\ge1$, its $\mathsf X$. So these buckets are the $3j$ buckets of $W_j$, and each of them has all its $\mathsf F$'s. Every $\mathsf F$ placed so far lies in a bucket that has its $\mathsf X$, hence in $W_j$. So the $jT$ pieces $\mathsf F$ placed so far are exactly the $\mathsf F$'s of the buckets of $W_j$, and $\sum_{i\in W_j}a_i=jT$. The three buckets $W_j\setminus W_{j-1}$ opened in window $j$ therefore have numbers summing to $T$, and these $s$ triples partition the indices. As 3-Partition is $\NP$-hard in the strong sense, this proves the claim.
\end{proof}

Each of Sections~\ref{sec:A}--\ref{sec:C} defines buckets and a lock and proves \ref{G1}--\ref{G5}. For \ref{G5} the work is a \emph{tiling lemma}, which uses only Lemma~\ref{lem:exactfill} and is the same for every rotation model, and an \emph{order lemma}, which is where the rotation model enters.

\section{Instantaneous rotation: proof of Theorem~\ref{thm:A}}\label{sec:A}

\subsection{The construction}\label{sec:Acons}

\paragraph{Buckets.} For $a\ge1$ the bucket $B(a)$ has local columns $1,\dots,4a+6$ and is followed by a filled column. Its filled cells are $(1,2)$, $(4,2)$ and the row-$2$ cells of columns $5,\dots,4a+2$; all its other cells are unfilled (Figure~\ref{fig:A}(a)):
\begin{itemize}[leftmargin=*,nosep]
\item the \emph{far region}, columns $1$--$4$: row $2$ is \texttt{\#..\#}, row $1$ is unfilled;
\item the \emph{tunnel}, columns $5,\dots,4a+2$: row $2$ is filled (the \emph{roof}), row $1$ is unfilled;
\item the \emph{mouth}, columns $4a+3,\dots,4a+6$: both rows are unfilled.
\end{itemize}
The bucket has $6+(4a-2)+8=4(a+3)$ unfilled cells. Its intended fill (Figure~\ref{fig:A}(b)) uses the word $\pS\,\pI^a\,\pO\,\pO$: the \emph{opener} $\pS$ on $(1,1),(2,1),(2,2),(3,2)$; $\pI$'s in row $1$ on columns $3$--$6$, $7$--$10$, \dots, $4a-1$--$4a+2$, the \emph{deepest} one, on $3$--$6$, first; and $\pO$'s on columns $4a+3,4a+4$ and $4a+5,4a+6$.

\paragraph{The T-lock.} Three columns at the right edge of the board, preceded by a filled column: row $1$ is \texttt{\#.\#} and row $2$ is \texttt{...}. Its four unfilled cells form a $\pT\dn$, with the bar in row $2$ and the stem in row $1$ (Figure~\ref{fig:A}(c)).

\begin{lemma}[T-lock]\label{lem:Tlock}
On every board that ends with the T-lock, every placement with a cell in the lock is the $\pT\dn$ that covers the whole lock.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sep} such a placement lies in the three lock columns. The stem cell's only unfilled neighbour in rows $1$--$2$ is the cell above it, so a piece covering the stem is a $\pT\dn$, $\pJ\dn$ or $\pL\dn$ whose bar lies in row $2$ over the lock; a $\pJ\dn$ or $\pL\dn$ would need a column outside the lock. A piece that covers a bar cell but not the stem has all its cells in row $2$ of the lock, which has only three cells.
\end{proof}

\paragraph{The instance $G_A(P)$.} The board consists of a filled column, $B(a_1)$, a filled column, $B(a_2)$, \dots, $B(a_{3s})$, a filled column, and the T-lock. The sequence is
\[
(\pS^3\,\pI^T\,\pO^6)^s\ \ \pT .
\]

\begin{lemma}\label{lem:Ainst}
$G_A(P)$ has $4sT+21s+4$ columns and no full or empty row, its sequence has $s(T+9)+1$ pieces, it is computable in time polynomial in $sT$, and the pieces before the $\pT$ have the total area of the buckets. So \ref{G1}--\ref{G3} hold with $\mathsf X=\pS$, $\mathsf F=\pI$, $\mathsf Y=\pO$, $k=2$, $\ell=\pT$.
\end{lemma}

\begin{proof}
Width: $1+\sum_i(4a_i+7)+3=4sT+21s+4$. Every row has an unfilled cell of the lock and a filled cell in column $1$. Area: $\sum_i4(a_i+3)=4(sT+3s)$, the area of $3s$ pieces $\pS$, $sT$ pieces $\pI$ and $6s$ pieces $\pO$. Condition \ref{G2} is Lemma~\ref{lem:Tlock}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.36cm,y=0.36cm]
\begin{scope}
\WallsA \Grid{16} \ColNums{15}
\node[left,font=\tiny] at (0,1.5) {2}; \node[left,font=\tiny] at (0,0.5) {1};
\draw[decorate,decoration={brace,amplitude=3pt}] (1,2.15) -- (5,2.15) node[midway,above=2pt,font=\scriptsize] {far};
\draw[decorate,decoration={brace,amplitude=3pt}] (5,2.15) -- (11,2.15) node[midway,above=2pt,font=\scriptsize] {tunnel};
\draw[decorate,decoration={brace,amplitude=3pt}] (11,2.15) -- (15,2.15) node[midway,above=2pt,font=\scriptsize] {mouth};
\node[font=\scriptsize] at (8,-1.7) {(a) the bucket $B(2)$};
\end{scope}
\begin{scope}[shift={(20,0)}]
\WallsA
\fill[cS] (1,0) rectangle (3,1) (2,1) rectangle (4,2);
\fill[cI] (3,0) rectangle (11,1);
\fill[cO] (11,0) rectangle (15,2);
\Grid{16}
\draw[line width=0.8pt] (1,0)--(3,0)--(3,1)--(4,1)--(4,2)--(2,2)--(2,1)--(1,1)--cycle (3,0) rectangle (7,1) (7,0) rectangle (11,1) (11,0) rectangle (13,2) (13,0) rectangle (15,2);
\path[font=\scriptsize\sffamily] (2.5,0.5) node {S} (5,0.5) node {I} (9,0.5) node {I} (12,1) node {O} (14,1) node {O};
\ColNums{15}
\node[font=\scriptsize] at (8,-1.7) {(b) its intended fill $\pS\,\pI\,\pI\,\pO\,\pO$};
\end{scope}
\begin{scope}[shift={(0,-7.5)}]
\fill[fillc] (0,0) rectangle (1,2) (1,0) rectangle (2,1) (3,0) rectangle (4,1);
\Grid{4}
\node[font=\scriptsize] at (2,-1.7) {(c) T-lock};
\end{scope}
\foreach \dx/\lab in {6/1,14/2,22/3,30/4} {
\begin{scope}[shift={(\dx,-7.5)}]
\fill[fillc] (0,0) rectangle (1,2) (1,1) rectangle (2,2) (4,1) rectangle (6,2);
\Sky{6}
\draw[gray!60,line width=0.15pt] (0,0) grid (6,2);
\draw[line width=0.6pt] (0,2)--(0,0)--(6,0);
\foreach \c in {0,...,5} \node[below,font=\tiny,inner sep=1pt] at (\c+0.5,0) {\c};
\end{scope}}
\begin{scope}[shift={(6,-7.5)}]
\filldraw[fill=cS,line width=0.8pt] (1,2)--(3,2)--(3,3)--(4,3)--(4,4)--(2,4)--(2,3)--(1,3)--cycle;
\fill (2.5,2.5) circle (0.13);
\end{scope}
\begin{scope}[shift={(14,-7.5)}]
\filldraw[fill=cS,line width=0.8pt] (2,2)--(3,2)--(3,1)--(4,1)--(4,3)--(3,3)--(3,4)--(2,4)--cycle;
\fill (2.5,2.5) circle (0.13);
\end{scope}
\begin{scope}[shift={(22,-7.5)}]
\filldraw[fill=cS,line width=0.8pt] (2,1)--(3,1)--(3,0)--(4,0)--(4,2)--(3,2)--(3,3)--(2,3)--cycle;
\fill (2.5,1.5) circle (0.13);
\end{scope}
\begin{scope}[shift={(30,-7.5)}]
\filldraw[fill=cS,line width=0.8pt] (1,0)--(3,0)--(3,1)--(4,1)--(4,2)--(2,2)--(2,1)--(1,1)--cycle;
\fill (2.5,1.5) circle (0.13);
\end{scope}
\draw[-{Stealth[length=3pt]}] (12.3,-5.5) -- (13.7,-5.5) node[midway,above,font=\tiny] {CW};
\draw[-{Stealth[length=3pt]}] (20.3,-5.5) -- (21.7,-5.5) node[midway,above,font=\tiny] {D};
\draw[-{Stealth[length=3pt]}] (28.3,-5.5) -- (29.7,-5.5) node[midway,above,font=\tiny] {CW};
\node[font=\scriptsize] at (21,-9.2) {(d) the opener $\pS$ enters the far region; the dot marks the centre};
\end{tikzpicture}
\caption{Theorem~\ref{thm:A}, with filled cells grey and local column numbers below. (a) The bucket $B(2)$, between the filled columns $0$ and $15$. (b) Its intended fill. (c) The T-lock, preceded by a filled column; only a $\pT\dn$ fills it. (d) The path of the opener (Lemma~\ref{lem:Acomp}), drawn on columns $0$--$5$ and rows $1$--$4$. Its third state covers $(3,1)$, which is the first cell of the deepest $\pI$; once that $\pI$ is placed the slot cannot be reached (Lemma~\ref{lem:Aorder}(a)).}\label{fig:A}
\end{figure}

\subsection{Completeness}

\begin{lemma}\label{lem:Acomp}
If $P$ is a yes-instance, then under \Rd{ROT-INST} some play of $G_A(P)$ places all pieces and leaves the board empty after the $\pT$.
\end{lemma}

\begin{proof}
Let $S_1,\dots,S_s$ be triples with sum $T$. In window $j$ the three $\pS$'s go to the far regions of the buckets of $S_j$; then come the $\pI$'s of these buckets, $a_i$ to $B(a_i)$, deepest first; then two $\pO$'s into each of their mouths. After the last window the $\pT$ goes into the lock. In local coordinates the moves are:
\begin{itemize}[leftmargin=*,nosep]
\item $\pS$: start in state $1$ on $(1,3),(2,3),(2,4),(3,4)$ with centre $(2,3)$; $\mv{CW}$ to the vertical state on $(2,3),(2,4),(3,2),(3,3)$; $\mv D$ to $(2,2),(2,3),(3,1),(3,2)$, centre $(2,2)$; $\mv{CW}$ to $(1,1),(2,1),(2,2),(3,2)$ (Figure~\ref{fig:A}(d)). Every cell on the way is in the sky or an unfilled cell of the far region; $(3,1)$ is unfilled because the bucket's $\pI$'s come later.
\item $\pI$: start horizontal above the mouth, $\mv D$ twice (into row $2$, then row $1$, as the mouth is unfilled), then $\mv L$ along row $1$ to its target. It passes the row-$1$ cells of the mouth and tunnel cells to the right of every $\pI$ already placed in the bucket, which are unfilled because the $\pI$'s go deepest first.
\item $\pO$: straight down into the mouth. $\pT$: straight down into the lock, as a $\pT\dn$.
\end{itemize}
No row is full before the $\pT$, which keeps a lock cell of each row unfilled. When the $\pT$ locks, every other cell is filled; both rows clear and the board is empty.
\end{proof}

\subsection{Two facts about \texorpdfstring{\Rd{ROT-INST}}{ROT-INST} on two rows}

\begin{lemma}\label{lem:inst}
Under \Rd{ROT-INST} on a $2$-row board:
\begin{enumerate}[label=(\alph*),nosep]
\item A move is legal if and only if each of its new cells lies in columns $1,\dots,c$, in a row $\ge1$, and is unfilled. So every state reachable on a board $B$ is reachable on every board $B'\subseteq B$.
\item No turn produces an $\pI$ that is horizontal in row~$1$, and such an $\pI$ cannot turn. So on every path the first horizontal state of an $\pI$ in row $1$ is entered by a $\mv D$ from a horizontal $\pI$ in row $2$ above four unfilled row-$1$ cells; from then on the $\pI$ stays horizontal in row $1$ and moves only by $\mv L$ and $\mv R$. A horizontal $\pI$ in row $2$ needs four consecutive unfilled row-$2$ cells.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the definition of \Rd{ROT-INST}, and the start states do not depend on the board. (b) An $\pI$ turns about its centre, the second cell of the horizontal $\pI$. A vertical $\pI$ with centre in row $c_0$ covers rows $c_0-2,\dots,c_0+1$ (state $1$) or $c_0-1,\dots,c_0+2$ (state $3$), so a legal one has $c_0\ge2$, and a turn makes it horizontal in row $c_0\ge2$. A horizontal $\pI$ in row $1$ would turn into a vertical one that reaches row $0$ or below. Start states lie above row $2$, and $\mv L$, $\mv R$ keep the row and the orientation, so the first horizontal row-$1$ state on a path is entered by $\mv D$; afterwards $\mv D$ is blocked by the floor and turns are illegal.
\end{proof}

\subsection{Tiling and order}

Fix a play that places all pieces before the $\pT$, and a bucket $B(a)$ with local columns. By Lemma~\ref{lem:exactfill} the pieces placed in the buckets are the $\pS$'s, $\pI$'s and $\pO$'s, and they tile the buckets exactly.

\begin{lemma}[rigid tiling]\label{lem:Atiling}
The pieces in $B(a)$ are: the $\pS$ on $(1,1),(2,1),(2,2),(3,2)$; exactly $a$ pieces $\pI$, in row $1$ on columns $3+4k,\dots,6+4k$ for $0\le k<a$; and two $\pO$'s, on columns $4a+3,4a+4$ and $4a+5,4a+6$.
\end{lemma}

\begin{proof}
(i) The cell $(1,1)$ has the single unfilled neighbour $(2,1)$: above it is $(1,2)$, to its left the filled column $0$. Among $\pS$, $\pI$, $\pO$, a piece that contains $(1,1)$ and $(2,1)$ is the $\pI$ on row-$1$ columns $1$--$4$, which leaves $(2,2),(3,2)$ as a two-cell hole above covered cells and between filled cells, which no piece fills; or the $\pS$ of the statement (an $\pO$ needs $(1,2)$). So every bucket contains this $\pS$; there are $3s$ buckets and $3s$ pieces $\pS$, so each bucket contains exactly one $\pS$.
(ii) The cell $(3,1)$ then has the single unfilled neighbour $(4,1)$, which has the single further unfilled neighbour $(5,1)$, which has $(6,1)$ (the roof is above). So the piece covering $(3,1)$ is the $\pI$ on $3$--$6$.
(iii) Every piece other than an $\pI$ has a row-$2$ cell, and its row-$1$ cells lie within two columns of its row-$2$ cells. The only unfilled row-$2$ cells left in the bucket are those of the mouth (the far ones are the $\pS$'s), so such a piece covers at most the tunnel cells $4a+1$ and $4a+2$ of row $1$. The row-$1$ cells from column $3$ on are covered by $\pI$'s in consecutive blocks of four starting at $3$, up to the first cell covered by a piece other than an $\pI$. If such a piece covered $(4a+1,1)$ or $(4a+2,1)$, the blocks would cover $3,\dots,4a$ or $3,\dots,4a+1$, runs of length $4a-2$ or $4a-1$: impossible. So the blocks end at $4a+2$ ($a$ pieces $\pI$), or they continue with the block $4a+3,\dots,4a+6$; then the row-$2$ cells of the mouth lie over covered cells between the roof and the filled column, so they hold an $\Itwo$ ($a+2$ pieces $\pI$ in all).
(iv) There are $sT=\sum_ia_i$ pieces $\pI$, so every bucket holds exactly $a_i$ of them, and its mouth holds $\pO$'s only, as no $\pS$ is left by (i). An $\pO$ on columns $4a+4,4a+5$ would leave two one-column holes; so the $\pO$'s are as stated.
\end{proof}

\begin{lemma}[order]\label{lem:Aorder}
Under \Rd{ROT-INST}, in $B(a)$ the $\pS$ is placed before the deepest $\pI$ (on $3$--$6$), the deepest $\pI$ before every other $\pI$ of the bucket, and every $\pI$ before both $\pO$'s.
\end{lemma}

\begin{proof}
(a) The four cells of the $\pS$'s target are carried by exactly two \Rd{ROT-INST} states: state $1$ with centre $(2,1)$ and state $3$ with centre $(2,2)$. Neither lies above row $2$, so neither is a start state. The states from which one move leads to them are: for $\mv L$, the target shifted one column right, which contains $(3,1)$ and $(4,2)$; for $\mv R$, the target shifted left, which meets column $0$; for $\mv D$, the target shifted up, which contains $(1,2)$; for $\mv{CW}$ and $\mv{CCW}$ into state $1$, the vertical states with centre $(2,1)$, which reach row $0$; for $\mv{CCW}$ into state $3$, the vertical $\pS$ on $(1,2),(1,3),(2,1),(2,2)$, which contains $(1,2)$; and for $\mv{CW}$ into state $3$, the vertical $\pS$ on $(2,2),(2,3),(3,1),(3,2)$. Each of them meets a filled cell, a wall or the floor once $(3,1)$ is filled. So once $(3,1)$ is filled, the target is not reachable, on any board. The deepest $\pI$ covers $(3,1)$, so the $\pS$ comes before it.
(b) By Lemma~\ref{lem:inst}(b), an $\pI$ becomes horizontal in row $1$ only by a $\mv D$ from a horizontal $\pI$ in row $2$ and afterwards moves only by $\mv L$ and $\mv R$, inside the row-$1$ run of its bucket (Lemma~\ref{lem:sep}). In $B(a)$ the only four consecutive unfilled row-$2$ cells are those of the mouth, so the $\pI$ becomes horizontal in row $1$ in the mouth. To reach $3$--$6$ it then passes every row-$1$ cell $7,\dots,4a+6$, which must be unfilled; so no other $\pI$ of the bucket is placed before it.
(c) Once an $\pO$ is in the mouth, the mouth has no four consecutive unfilled row-$2$ cells, so by (b) no $\pI$ becomes horizontal in row $1$ in the bucket any more.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Conditions \ref{G1}--\ref{G3} hold by Lemma~\ref{lem:Ainst} and \ref{G4} by Lemma~\ref{lem:Acomp}. For \ref{G5}, Lemma~\ref{lem:Atiling} gives one $\pS$, $a_i$ pieces $\pI$ and two pieces $\pO$ per bucket, and Lemma~\ref{lem:Aorder} gives the order: the $\pS$ before the deepest $\pI$, which comes before the other $\pI$'s, and every $\pI$ before both $\pO$'s. Proposition~\ref{prop:scheme} gives strong $\NP$-hardness, and Proposition~\ref{prop:np} with Lemma~\ref{lem:models} gives membership in $\NP$.
\end{proof}

\section{Super Rotation System: proof of Theorem~\ref{thm:B}}\label{sec:B}

Under SRS a kick test is tried only when the earlier tests are blocked, so, unlike Lemma~\ref{lem:inst}(a), filling a cell can make a move possible. Our bucket uses this: the $\pZ$ in the mouth blocks an early test, and only then can an $\pI$ reach row $1$ of the tunnel.

\subsection{The construction}

\paragraph{Buckets.} For $a\ge1$ let $m=4a+1$. The bucket $B'(a)$ has local columns $1,\dots,4a+5$ and is followed by a filled column (Figure~\ref{fig:B}(a)):
\begin{itemize}[leftmargin=*,nosep]
\item the \emph{tunnel}, columns $1,\dots,4a$: row $2$ is filled (the roof), row $1$ is unfilled; its left end is the filled column $0$, a dead end;
\item the \emph{mouth}, columns $m,\dots,m+4$: row $2$ is \texttt{....\#} and row $1$ is \texttt{..\#..}.
\end{itemize}
The bucket has $4a+8$ unfilled cells. Its intended fill uses the word $\pZ\,\pI^a\,\pO$: the opener $\pZ$ on $(m+2,2),(m+3,2),(m+3,1),(m+4,1)$; $\pI$'s in row $1$ on columns $1$--$4$, $5$--$8$, \dots, $4a-3$--$4a$; and the $\pO$ on columns $m,m+1$.

\paragraph{The instance $G_B(P)$.} The board consists of a filled column, $B'(a_1)$, a filled column, \dots, $B'(a_{3s})$, a filled column, and the T-lock of Section~\ref{sec:Acons}. The sequence is
\[
(\pZ^3\,\pI^T\,\pO^3)^s\ \ \pT .
\]

\begin{lemma}\label{lem:Binst}
$G_B(P)$ has $4sT+18s+4$ columns and no full or empty row, its sequence has $s(T+6)+1$ pieces, it is computable in time polynomial in $sT$, and the pieces before the $\pT$ have the total area of the buckets. So \ref{G1}--\ref{G3} hold with $\mathsf X=\pZ$, $\mathsf F=\pI$, $\mathsf Y=\pO$, $k=1$, $\ell=\pT$.
\end{lemma}

\begin{proof}
Width: $1+\sum_i(4a_i+6)+3$. Every row has an unfilled cell of the lock and a filled cell in column $1$. Area: $\sum_i(4a_i+8)$, the area of $3s$ pieces $\pZ$, $sT$ pieces $\pI$ and $3s$ pieces $\pO$. Condition \ref{G2} is Lemma~\ref{lem:Tlock}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.36cm,y=0.36cm]
\begin{scope}
\WallsB \Grid{15} \ColNums{14}
\node[left,font=\tiny] at (0,1.5) {2}; \node[left,font=\tiny] at (0,0.5) {1};
\draw[decorate,decoration={brace,amplitude=3pt}] (1,2.15) -- (9,2.15) node[midway,above=2pt,font=\scriptsize] {tunnel};
\draw[decorate,decoration={brace,amplitude=3pt}] (9,2.15) -- (14,2.15) node[midway,above=2pt,font=\scriptsize] {mouth};
\node[font=\scriptsize] at (7.5,-1.7) {(a) the bucket $B'(2)$, $m=9$};
\end{scope}
\begin{scope}[shift={(20,0)}]
\WallsB
\fill[cI] (1,0) rectangle (9,1);
\fill[cO] (9,0) rectangle (11,2);
\fill[cZ] (11,1) rectangle (13,2) (12,0) rectangle (14,1);
\Grid{15}
\draw[line width=0.8pt] (1,0) rectangle (5,1) (5,0) rectangle (9,1) (9,0) rectangle (11,2) (11,1)--(12,1)--(12,0)--(14,0)--(14,1)--(13,1)--(13,2)--(11,2)--cycle;
\path[font=\scriptsize\sffamily] (3,0.5) node {I} (7,0.5) node {I} (10,1) node {O} (12.5,0.5) node {Z};
\ColNums{14}
\node[font=\scriptsize] at (7.5,-1.7) {(b) its intended fill $\pZ\,\pI\,\pI\,\pO$};
\end{scope}
\end{tikzpicture}

\medskip
\begin{tikzpicture}[x=0.3cm,y=0.3cm]
\foreach \dx in {0,18,36} {
\begin{scope}[shift={(\dx,0)}]
\WallsB
\fill[cZ] (11,1) rectangle (13,2) (12,0) rectangle (14,1);
\Sky{15}
\draw[gray!60,line width=0.15pt] (0,0) grid (15,2);
\draw[line width=0.6pt] (0,2)--(0,0)--(15,0)--(15,2);
\draw[line width=0.6pt] (11,1)--(12,1)--(12,0)--(14,0)--(14,1)--(13,1)--(13,2)--(11,2)--cycle;
\end{scope}}
\filldraw[fill=cI,line width=0.8pt] (6,2) rectangle (10,3);
\filldraw[fill=cI,line width=0.8pt] (27,0) rectangle (28,4);
\filldraw[fill=cI,line width=0.8pt] (42,0) rectangle (46,1);
\draw[line width=1pt,dashed,red!70!black] (45,1) rectangle (49,2);
\draw[line width=0.9pt,dashed,blue!60!black] (37,0) rectangle (41,1);
\draw[-{Stealth[length=3pt]}] (41.9,0.5) -- (41.1,0.5);
\draw[-{Stealth[length=3pt]}] (15.4,2) -- (17.6,2) node[midway,above,font=\tiny] {$0\to\mathsf L$};
\draw[-{Stealth[length=3pt]}] (33.4,2) -- (35.6,2) node[midway,above,font=\tiny] {$\mathsf L\to2$};
\node[font=\scriptsize] at (25.5,-1.8) {(c) a filler $\pI$ enters the tunnel after the $\pZ$: flat above the board, then test~$3$, then test~$4$};
\end{tikzpicture}
\caption{Theorem~\ref{thm:B}. (a) The bucket $B'(2)$ ($m=9$), between the filled columns $0$ and $14$. (b) Its intended fill. (c) The deepest $\pI$ after the $\pZ$ (Lemma~\ref{lem:Bcomp}), on rows $1$--$4$: it starts flat in row $3$ on columns $m-3,\dots,m$; the turn $0\to\mathsf L$ passes the roof by test $3$ to the vertical $\pI$ in column $m$; in the turn $\mathsf L\to2$, test $3$ (red, dashed: row $2$, columns $m,\dots,m+3$) meets the $\pZ$, so test $4$ puts the $\pI$ in row $1$, from where it slides left to its block (blue, dashed). On the empty bucket test $3$ succeeds and the $\pI$ stays in row $2$.}\label{fig:B}
\end{figure}

\subsection{Completeness}

\begin{lemma}\label{lem:Bcomp}
If $P$ is a yes-instance, then under \Rd{ROT-SRS} some play of $G_B(P)$ places all pieces and leaves the board empty after the $\pT$.
\end{lemma}

\begin{proof}
In window $j$ the three $\pZ$'s go into the mouths of the buckets of $S_j$, then come their $\pI$'s, deepest first, and then their $\pO$'s; finally the $\pT$ goes into the lock. In local coordinates, with Table~\ref{tab:kicks}:
\begin{itemize}[leftmargin=*,nosep]
\item $\pZ$: start in state $\mathsf L$ on $(m+3,3),(m+3,4),(m+4,4),(m+4,5)$ and move $\mv D$ once. The turn $\mathsf L\to2$ then tries test $1$, which meets $(m+4,2)$ and the filled column $m+5$, and test $2$, which meets $(m+4,2)$; test $3$, $(-1,-1)$, puts the $\pZ$ on its target.
\item $\pI$: start in state $0$ in row $3$ on columns $m-3,\dots,m$. In the turn $0\to\mathsf L$, tests $1$ and $2$ put the vertical $\pI$ in columns $m-2$ and $m-3$ and meet the roof, and test $3$, $(+2,0)$, gives the vertical $\pI$ in column $m$, rows $1$--$4$. In the turn $\mathsf L\to2$, tests $1$ and $2$ (row $2$, columns $m-1,\dots,m+2$ and $m-3,\dots,m$) meet the roof, test $3$ (row $2$, columns $m,\dots,m+3$) meets the $\pZ$, and test $4$, $(-2,-1)$, puts the $\pI$ in row $1$ on columns $m-3,\dots,m$ (Figure~\ref{fig:B}(c)). It then moves $\mv L$ to its block. Test $4$ needs row $1$, columns $m-3,\dots,m$, to be unfilled, and the slide needs the tunnel cells right of the block; both hold until the last $\pI$ is in place, as the $\pI$'s go deepest first.
\item $\pO$: straight down onto columns $m,m+1$. $\pT$: straight down into the lock, in state $2$.
\end{itemize}
As in Lemma~\ref{lem:Acomp}, no row is full before the $\pT$, and the $\pT$ clears both rows and leaves the board empty.
\end{proof}

\subsection{Tiling and order}

Fix a play that places all pieces before the $\pT$, and a bucket $B'(a)$ with local columns. By Lemma~\ref{lem:exactfill} the pieces placed in the buckets are the $\pZ$'s, $\pI$'s and $\pO$'s, and they tile the buckets exactly.

\begin{lemma}[rigid tiling]\label{lem:Btiling}
The pieces in $B'(a)$ are the $\pZ$, the $a$ pieces $\pI$ and the $\pO$ of the intended fill.
\end{lemma}

\begin{proof}
(i) The cell $(m+4,1)$ has the single unfilled neighbour $(m+3,1)$, whose only other unfilled neighbour is $(m+3,2)$; a fourth cell must be $(m+2,2)$, since $(m+4,2)$ is filled. So every bucket contains the $\pZ$ of the intended fill, and as there are $3s$ pieces $\pZ$, exactly one.
(ii) Among $\pZ$, $\pI$, $\pO$, no piece other than an $\pI$ covers a tunnel cell: an $\pO$ has no cell outside its two columns, which would need unfilled row-$2$ cells, and the row-$1$ cell of a $\pZ$ outside its row-$2$ columns is on its right, so its row-$1$ cells lie at columns $\ge m+1$. The tunnel is a dead end, so its row-$1$ cells are covered by $\Ione$'s in blocks of four from column $1$; a block after $4a$ would need $(m+2,1)$. An $\Itwo$ would need row $2$, columns $m,\dots,m+3$, but the $\pZ$ takes $(m+2,2)$ and $(m+3,2)$. So the bucket holds exactly $a$ pieces $\pI$, on $1,\dots,4a$.
(iii) The cells of columns $m$ and $m+1$ are then a $2\times2$ hole, which takes an $\pO$.
\end{proof}

\begin{lemma}[order]\label{lem:Border}
Under \Rd{ROT-SRS}, in $B'(a)$ the $\pZ$ is placed before every $\pI$, and every $\pI$ before the $\pO$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:Btiling}, the only placements ever made in the bucket are those of the intended fill. Once the $\pO$ is placed, no unfilled row-$1$ cell of the tunnel is joined to an unfilled row-$2$ cell, so the tunnel cells form a component of $U(B)$ without sky; by Lemma~\ref{lem:sky}, as SRS has no jumps (Lemma~\ref{lem:models}), no $\pI$ enters the tunnel any more. Hence every $\pI$ precedes the $\pO$, and the first piece placed in the bucket is the $\pZ$ or an $\pI$. It remains to show:

\emph{On the empty bucket, whatever the other buckets contain, no reachable state of an $\pI$ meets a tunnel cell.} A vertical $\pI$ and a horizontal $\pI$ in row $2$ cannot meet a tunnel cell, which has the roof above it. Every horizontal $\pI$ in the row-$1$ run $1,\dots,m+1$ meets the tunnel, since its left end is at most $m-2=4a-1$. So the first state on a path that meets the tunnel is a horizontal $\pI$ in row $1$ that is entered neither by $\mv L$ or $\mv R$ (its predecessor would be a horizontal row-$1$ $\pI$ in the same run, which already meets the tunnel) nor by $\mv D$ (the roof is above it). It is entered by a turn from a vertical $\pI$.

In box coordinates, a vertical $\pI$ has $y_0\ge1$. By Table~\ref{tab:kicks}, a turn puts a horizontal $\pI$ into row $1$ only at $\mathsf R\to0$ test $5$, $(-1,-2)$; $\mathsf L\to0$ test $4$, $(+1,-2)$; $\mathsf R\to2$ test $5$, $(+2,-1)$; or $\mathsf L\to2$ test $4$, $(-2,-1)$; each time with $y_0=1$. Every other test into state $0$ or $2$ has a vertical offset $\ge0$ and lands in row $\ge y_0+1\ge2$. In each of these four cases the result covers the four box columns shifted by the kick, which include the column $v$ of the vertical $\pI$, so the result contains $(v,1)$; and $(v,2)$ is unfilled, as the vertical $\pI$ covered it. The result meets the tunnel, so it lies in the row-$1$ run $1,\dots,m+1$, in which only the columns $m$ and $m+1$ have row $2$ unfilled. So $v\in\{m,m+1\}$.

From such a vertical $\pI$ ($y_0=1$, $v\in\{m,m+1\}$) a turn takes its first legal test. For $\mathsf R\to0$ and $\mathsf L\to0$, test $1$ is a horizontal $\pI$ in row $3$, on columns $v-2,\dots,v+1$ or $v-1,\dots,v+2$, which lie inside the board and in the sky, so it is legal. For $\mathsf R\to2$, tests $1$, $2$ and $3$ lie in row $2$ and test $4$ is in row $4$ on columns $v-3,\dots,v$, in the sky; so $\mathsf R\to2$ stops at test $4$ or earlier and never reaches test $5$. For $\mathsf L\to2$, test $1$ is row $2$, columns $v-1,\dots,v+2$, which is $m,\dots,m+3$ for $v=m+1$; for $v=m$, tests $1$ and $2$ meet the roof and test $3$, $(+1,0)$, is row $2$, columns $m,\dots,m+3$. These cells are unfilled while the bucket is empty, so $\mathsf L\to2$ stops at test $1$ or $3$ and never reaches test $4$. Every test cell used here lies in rows $1$--$2$ of columns $m-3,\dots,m+4$ of this bucket or in the sky, never in another bucket; so the conclusion holds for every $a\ge1$ and any contents of the other buckets.

So the first piece placed in the bucket is not an $\pI$ (its placement would meet the tunnel), and it is not the $\pO$; it is the $\pZ$, which therefore precedes every $\pI$.
\end{proof}

The same analysis shows how the $\pZ$ releases the tunnel: it covers $(m+2,2)$ and $(m+3,2)$, which blocks $\mathsf L\to2$ test $1$ for $v=m+1$ and test $3$ for $v=m$, so test $4$ puts the $\pI$ in row $1$.

\subsection{Proof of Theorem~\ref{thm:B}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Conditions \ref{G1}--\ref{G3} hold by Lemma~\ref{lem:Binst} and \ref{G4} by Lemma~\ref{lem:Bcomp}. Lemmas~\ref{lem:Btiling} and~\ref{lem:Border} give \ref{G5} with one $\pZ$, $a_i$ pieces $\pI$ and one $\pO$ per bucket. Proposition~\ref{prop:scheme} gives strong $\NP$-hardness, and Proposition~\ref{prop:np} with Lemma~\ref{lem:models} gives membership in $\NP$.
\end{proof}

\section{Shifts and drops: proof of Theorem~\ref{thm:C}}\label{sec:C}

\subsection{\texorpdfstring{\Rd{ROT-BOX}}{ROT-BOX} on two rows}

\begin{proof}[Proof of Proposition~\ref{prop:box}]
Every path with $\mv L$, $\mv R$ and $\mv D$ only is a \Rd{ROT-BOX} path from the same start state. Conversely, take a \Rd{ROT-BOX} path to a lock placement $P$ in rows $1$--$2$, and let $s^*$ be the state produced by its last turn; if there is none, we are done. After $s^*$ only $\mv L$, $\mv R$ and $\mv D$ follow, which keep the orientation, and $P$ has height at most two, so $s^*$ is flat. A \Rd{ROT-BOX} turn keeps the $k\times k$ box. The argument uses the reading of \cite[\S6.4]{bdh04} in Section~\ref{sec:rot}: a bounding box that is not aligned with the grid is shifted left and \emph{up} (a shift down would break the argument). Then, for $\pT$, $\pJ$, $\pL$, $\pS$ and $\pZ$ ($k=3$) the vertical states fill box rows $0$--$2$ and the flat states lie in box rows $1$--$2$; for $\pI$ ($k=4$) the vertical states fill box rows $0$--$3$ and the flat states lie in box row $2$; the $\pO$ does not turn. The state before the last turn is vertical, so the bottom of the box is in a row $\ge1$, and $s^*$ lies wholly in rows $\ge2$. The state $s^*$ moved up by one row lies wholly above row $2$, above every filled cell, so it is a start state, and one $\mv D$ reaches $s^*$, which is unfilled. So $P$ is reached with $\mv L$, $\mv R$ and $\mv D$ alone.
\end{proof}

\subsection{The construction}

\paragraph{Buckets.} For $a\ge1$ the bucket $B''(a)$ has local columns $1,\dots,2a+5$ and is followed by a filled column. Its filled cells are $(1,2)$ and the \emph{shelf} $(2a+4,1)$; all its other cells are unfilled (Figure~\ref{fig:C}(a)). Its intended fill uses the word $\pT\,\pZ^a\,\pJ$: the opener $\pT\up$ with row-$1$ cells $1$--$3$ and stem $(2,2)$; for $i=1,\dots,a$ the filler $\pZ_i$ with row-$2$ cells $2i+1,2i+2$ and row-$1$ cells $2i+2,2i+3$; and the closer $\pJ\dn$ with row-$2$ cells $2a+3,\dots,2a+5$ and foot $(2a+5,1)$. It has $4a+8$ unfilled cells. We write $\pZ_0$ for the $\pT$ and $\pZ_{a+1}$ for the $\pJ$.

\paragraph{The O-lock.} The last two columns of the board, with all four cells unfilled, preceded by a filled column. By Lemma~\ref{lem:sep} a placement with a cell in it lies in its two columns, so it is the $\pO$ that covers the whole lock.

\paragraph{The instance $G_C(P)$.} The board consists of a filled column, $B''(a_1)$, a filled column, \dots, $B''(a_{3s})$, a filled column, and the O-lock. The sequence is
\[
(\pT^3\,\pZ^T\,\pJ^3)^s\ \ \pO .
\]

\begin{lemma}\label{lem:Cinst}
$G_C(P)$ has $2sT+18s+3$ columns and no full or empty row, its sequence has $s(T+6)+1$ pieces, it is computable in time polynomial in $sT$, and the pieces before the $\pO$ have the total area of the buckets. So \ref{G1}--\ref{G3} hold with $\mathsf X=\pT$, $\mathsf F=\pZ$, $\mathsf Y=\pJ$, $k=1$, $\ell=\pO$.
\end{lemma}

\begin{proof}
Width: $1+\sum_i(2a_i+6)+2$. Every row has an unfilled cell of the lock and a filled cell in column $1$. Area: $\sum_i(4a_i+8)$, the area of $3s$ pieces $\pT$, $sT$ pieces $\pZ$ and $3s$ pieces $\pJ$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.45cm,y=0.45cm]
\begin{scope}
\WallsC \Grid{11} \ColNums{10}
\node[left,font=\tiny] at (0,1.5) {2}; \node[left,font=\tiny] at (0,0.5) {1};
\node[font=\scriptsize] at (5.5,-1.7) {(a) the bucket $B''(2)$};
\end{scope}
\begin{scope}[shift={(14,0)}]
\WallsC
\fill[cT] (1,0) rectangle (4,1) (2,1) rectangle (3,2);
\fill[cZ] (3,1) rectangle (7,2) (4,0) rectangle (8,1);
\fill[cJ] (7,1) rectangle (10,2) (9,0) rectangle (10,1);
\Grid{11}
\draw[line width=0.8pt] (1,0)--(4,0)--(4,1)--(3,1)--(3,2)--(2,2)--(2,1)--(1,1)--cycle
 (3,1)--(4,1)--(4,0)--(6,0)--(6,1)--(5,1)--(5,2)--(3,2)--cycle
 (5,1)--(6,1)--(6,0)--(8,0)--(8,1)--(7,1)--(7,2)--(5,2)--cycle
 (7,1)--(9,1)--(9,0)--(10,0)--(10,2)--(7,2)--cycle;
\path[font=\scriptsize\sffamily] (2.5,0.5) node {T} (4.5,0.5) node {Z} (6.5,0.5) node {Z} (8.5,1.5) node {J};
\ColNums{10}
\node[font=\scriptsize] at (5.5,-1.7) {(b) its intended fill $\pT\,\pZ_1\,\pZ_2\,\pJ$};
\end{scope}
\begin{scope}[shift={(28,0)}]
\fill[fillc] (0,0) rectangle (1,2);
\Grid{3}
\node[font=\scriptsize] at (1.5,-1.7) {(c) O-lock};
\end{scope}
\end{tikzpicture}
\caption{Theorem~\ref{thm:C}. (a) The bucket $B''(2)$, between the filled columns $0$ and $10$, with the shelf $(8,1)$. (b) Its intended fill: the $\pT\up$, the chain $\pZ_1,\pZ_2$, and the $\pJ\dn$ with its foot beside the shelf. Each $\pZ_i$ has its right row-$1$ cell under a row-$2$ cell of $\pZ_{i+1}$ and its left row-$2$ cell over a row-$1$ cell of $\pZ_{i-1}$, so it cannot enter its slot once both neighbours are placed (Lemma~\ref{lem:Corder}). (c) The O-lock, preceded by a filled column.}\label{fig:C}
\end{figure}

\subsection{Completeness}

\begin{lemma}\label{lem:Ccomp}
If $P$ is a yes-instance, some play of $G_C(P)$ places all pieces and leaves the board empty after the $\pO$, using only start states, $\mv L$, $\mv R$ and $\mv D$. This play is legal under every rotation model, and its placements are lock placements under every model of Theorem~\ref{thm:C} and under \Rd{ROT-INST}.
\end{lemma}

\begin{proof}
In window $j$ the three $\pT$'s go to the buckets of $S_j$, then their $\pZ$'s, left to right, then their $\pJ$'s; finally the $\pO$ goes into the lock. Each $\pT\up$ falls with its row-$1$ cells at columns $2$--$4$, which needs row $2$, columns $2$--$4$, to be unfilled, as it is while $\pZ_1$ is absent; it then moves $\mv L$ once under $(1,2)$. Each $\pZ_i$ falls straight: on its way its row-$1$ cells pass row $2$ at columns $2i+2,2i+3$, unfilled while $\pZ_{i+1}$ is absent, and its last $\mv D$ needs $(2i+1,2)$, $(2i+2,1)$ and $(2i+3,1)$, which $\pZ_{i-1}$ leaves unfilled. Each $\pJ\dn$ and the $\pO$ fall straight. Translations and drops are legal whenever their new cells are unfilled, in every rotation model. When the $\pO$ locks every other cell is filled; both rows clear and the board is empty.
\end{proof}

\subsection{Tiling and order}

Fix a play that places all pieces before the $\pO$, and a bucket $B''(a)$ with local columns. By Lemma~\ref{lem:exactfill} the pieces placed in the buckets are the $\pT$'s, $\pZ$'s and $\pJ$'s, and they tile the buckets exactly.

\begin{lemma}[rigid tiling]\label{lem:Ctiling}
The pieces in $B''(a)$ are the $\pT\up$, $\pZ_1,\dots,\pZ_a$ and the $\pJ\dn$ of the intended fill.
\end{lemma}

\begin{proof}
(i) The cell $(1,1)$ has $(1,2)$ filled above it and the filled column $0$ to its left, so by Lemma~\ref{lem:sep} the piece covering it has column $1$ as its leftmost column and only the cell $(1,1)$ there. Among $\pT$, $\pZ$, $\pJ$, that is only the $\pT\up$ with row-$1$ cells $1$--$3$: the left column of a $\pJ\up$ has both rows, and that of a $\pZ$, $\pJ\dn$ or $\pT\dn$ only row $2$. So every bucket has this $\pT$, and as there are $3s$ pieces $\pT$, no other $\pT$ is placed anywhere.
(ii) By induction on $i=1,\dots,a$, assume that the cells left of column $2i+1$ are covered as in the intended fill. The cell $(2i+1,2)$ has covered cells to its left and below, so its piece contains $(2i+2,2)$. It is $\pZ_i$; or the $\pJ\dn$ with row-$2$ cells $2i+1,\dots,2i+3$ and foot $(2i+3,1)$; or the $\pT\dn$ with row-$2$ cells $2i+1,\dots,2i+3$ and stem $(2i+2,1)$. The $\pT\dn$ is excluded by (i), as every $\pT$ is the opener of a bucket. (Without this count the tiling is not unique for $a\ge2$: the other tilings put three $\pT$'s into one bucket.) The $\pJ\dn$ would isolate $(2i+2,1)$, which has covered cells to its left, to its right and above. A $\pJ\up$ would need $(2i+1,1)$, and a $\pZ$ one column further left would need $(2i,2)$. So it is $\pZ_i$.
(iii) The remaining cells, $(2a+3,2)$, $(2a+4,2)$, $(2a+5,2)$ and $(2a+5,1)$, take the $\pJ\dn$; a $\pZ$ there would need the shelf. As there are $3s$ pieces $\pJ$, there is one per bucket, and then $a$ pieces $\pZ$ per bucket.
\end{proof}

\begin{lemma}[order]\label{lem:Corder}
Under a rotation model as in Theorem~\ref{thm:C}, and under \Rd{ROT-INST}: (a) the target of the $\pT$ is reachable only while $\pZ_1$ is absent; (b) for $1\le i\le a$, the target of $\pZ_i$ is reachable only while $\pZ_{i-1}$ or $\pZ_{i+1}$ is absent. Hence the pieces of $B''(a)$ are placed in the order $\pT,\pZ_1,\dots,\pZ_a,\pJ$.
\end{lemma}

\begin{proof}
A target lies in rows $1$--$2$, so it is not a start state; we show that it has no legal predecessor. Under a model of Theorem~\ref{thm:C} the lock placements in rows $1$--$2$ are those reachable with $\mv L$, $\mv R$, $\mv D$, so it suffices to consider these moves; under \Rd{ROT-INST} we also consider turns.

$\mv L$, $\mv R$, $\mv D$. (a) The $\pT\up$ moved up by one row contains $(1,2)$; moved left it meets column $0$; moved right it contains $(4,1)$ and $(3,2)$, cells of $\pZ_1$. (b) $\pZ_i$ moved up contains $(2i+3,2)$, a cell of $\pZ_{i+1}$; moved right it contains $(2i+3,2)$ as well; moved left it contains $(2i,2)$ and $(2i+1,1)$, cells of $\pZ_{i-1}$.

Turns under \Rd{ROT-INST}. (a) The $\pT\up$ is state $2$ with centre $(2,1)$, the middle of its bar; the states that turn into it are the vertical $\pT$'s with centre $(2,1)$, which reach row $0$. (b) The flat $\pZ$ on the target of $\pZ_i$ is state $1$ with centre $(2i+2,1)$, the left cell of its row-$1$ pair, or state $3$ with centre $(2i+2,2)$, the right cell of its row-$2$ pair. The vertical states that turn into state $1$ have centre $(2i+2,1)$ and reach row $0$. The vertical $\pZ$ that turns clockwise into state $3$ is on $(2i+2,1),(2i+2,2),(2i+3,2),(2i+3,3)$ and contains $(2i+3,2)$; the one that turns counterclockwise into it is on $(2i+1,1),(2i+1,2),(2i+2,2),(2i+2,3)$ and contains $(2i+1,1)$.

So while the stated neighbours are present, the target has no legal predecessor, on any board. Order: the $\pT$ is placed while $\pZ_1$ is absent, so it precedes $\pZ_1$. If $\pZ_{i-1}$ precedes $\pZ_i$, then $\pZ_i$ is placed while $\pZ_{i-1}$ is present, hence while $\pZ_{i+1}$ is absent, so $\pZ_i$ precedes $\pZ_{i+1}$. Induction on $i$ gives the order.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:C} and Corollary~\ref{cor:thresholds}}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Conditions \ref{G1}--\ref{G3} hold by Lemma~\ref{lem:Cinst} and \ref{G4} by Lemma~\ref{lem:Ccomp}; Lemmas~\ref{lem:Ctiling} and~\ref{lem:Corder} give \ref{G5} with one $\pT$, $a_i$ pieces $\pZ$ and one $\pJ$ per bucket. Proposition~\ref{prop:scheme} gives strong $\NP$-hardness, under the models of the theorem and under \Rd{ROT-INST}. Membership in $\NP$: under a model of the theorem, a play is a sequence of lock placements in rows $1$--$2$, which are exactly those reachable with $\mv L$, $\mv R$ and $\mv D$, so the plays are the same as with these moves alone, and a certificate listing the placements is checked in polynomial time by a breadth-first search with these moves. Under \Rd{ROT-INST} membership is Proposition~\ref{prop:np}.
\end{proof}

Under \Rd{ROT-INST}, Theorem~\ref{thm:C} gives a second proof of the hardness in Theorem~\ref{thm:A}, with pieces $\pT$, $\pZ$, $\pJ$, $\pO$ instead of $\pS$, $\pI$, $\pO$, $\pT$.

\begin{proof}[Proof of Corollary~\ref{cor:thresholds}]
Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C} with Proposition~\ref{prop:box} and Lemma~\ref{lem:rotmin} give $\rS,\rC\le2$ under the four models, and $1$-row Tetris is solvable in linear time under every rotation model (Section~\ref{sec:problems}).
\end{proof}

\section{Scope of the constructions, and the class}\label{sec:scope}

\subsection{Each construction needs its rotation model}

\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Construction A} needs the last turn of the $\pS$ about BDH's centre. With $\mv L$, $\mv R$ and $\mv D$ alone, and so under \Rd{ROT-BOX} and \Rd{ROT-MIN}, the $\pS$ cannot reach its slot (each of its three translation predecessors meets a filled cell, Lemma~\ref{lem:Aorder}(a)), so by Lemmas~\ref{lem:exactfill} and~\ref{lem:Atiling}, which do not depend on the model, no play survives $G_A(P)$. Under \Rd{ROT-SRS} the slot stays reachable after the deepest $\pI$, by a kick, so Lemma~\ref{lem:Aorder}(a) fails; so does Lemma~\ref{lem:inst}(b), as SRS kicks a horizontal $\pI$ into row $1$ through openings of row $2$ that are $1$, $2$ or $3$ cells wide (Appendix~\ref{app:checks}). The construction also depends on the centre of the $\pS$: with the centre on the upper-left or the lower-right cell of the vertical $\pS$, the slot stays reachable after $(3,1)$ is filled. ACD's ``Classic Rotation System'', in which each piece rotates about a centre interior to it \cite[\S2, p.~3]{acd20}, does not fix the centres, so Theorem~\ref{thm:A} is stated for \Rd{ROT-INST} exactly.
\item \emph{Construction B} is specific to SRS. With $\mv L$, $\mv R$ and $\mv D$ alone the $\pZ$ cannot reach its slot: moved up or right it meets $(m+4,2)$, moved left it meets $(m+2,1)$. Under \Rd{ROT-INST} an exhaustive check finds no order in which $B'(a)$ can be filled, for $a=1,2$ (Appendix~\ref{app:checks}).
\item \emph{Construction C} covers \Rd{ROT-INST} and every model whose two-row lock placements are those of shifts and drops, but not SRS: there a $\pZ$ can enter its slot between its two neighbours by a kick, and more orders fill a bucket (for $a=1$ the orders $\pJ\pT\pZ$, $\pT\pJ\pZ$ and $\pT\pZ\pJ$; Appendix~\ref{app:checks}).
\end{itemize}

\subsection{The class \texorpdfstring{\Rd{ROT-REAS}}{ROT-REAS}}\label{sec:class}

Theorems~\ref{thm:A} and~\ref{thm:C} show that two members of \Rd{ROT-REAS}, \Rd{ROT-INST} and \Rd{ROT-MIN}, have $r^*=2$. A proof for every member at once may use, in its soundness part, only the no-jump and no-squeeze conditions. On two rows these are weak, for the following reasons; we sketch them, and nothing above depends on them.

Every unfilled row-$2$ cell has the sky above it, so a sealed side of a choke lies in row $1$, and only a \emph{horizontal choke} constrains anything: an unfilled row-$2$ cell $q$ whose two row-$2$ neighbours are filled, with the cell below $q$ unfilled, such that $q$ is the only unfilled row-$2$ cell above the run of unfilled row-$1$ cells below it. Then no piece other than an $\pI$ can have a cell in that run off the column of $q$. Write $\PermTwo(B)$ for the placements on $B$ that the two conditions do not exclude: the non-$\pI$ placements on unfilled cells, except those that a horizontal choke excludes; the $\Ione$'s on unfilled cells whose row-$1$ run has an unfilled row-$2$ cell above it; and the $\Itwo$'s on unfilled cells with a filled cell below one of them. In $\PermTwo$, an $\Ione$ never becomes possible once it is impossible, and an $\Itwo$ becomes impossible only when one of its cells is filled.

\begin{remark}[an obstruction to uniform window constructions]\label{rem:perm}
(i) Let $X$ be a non-$\pI$ lock placement reachable on $B$ with $\mv L$, $\mv R$ and $\mv D$ alone, and let $Y$ be an $\pI$ placement disjoint from $X$. Then $X\in\PermTwo(B\cup Y)$, unless $Y$ is an $\Itwo$ that covers a row-$2$ neighbour of the single row-$2$ cell of $X$. Indeed, $X$ can be excluded only by a horizontal choke $q\in X$; then $q$ is the only row-$2$ cell of $X$ (another one would be an unfilled row-$2$ neighbour of $q$), and both row-$2$ neighbours of $q$ are filled in $B\cup Y$. If both were filled in $B$, the last move into $X$ would start from $X$ moved up one row, three of whose cells lie in row $2$, one of them next to $q$, or from $X$ moved sideways, whose row-$2$ cell is next to $q$; both are impossible. So $Y$ fills a row-$2$ neighbour of $q$, and $Y$ is an $\Itwo$.

(ii) Say that $A$ must precede $B$ if placing $B$ first excludes $A$ or if $B$ rests on $A$. Under $\PermTwo$, by (i) and the facts above, from a non-$\pI$ placement $X$ this relation leads only to pieces that cover a row-$2$ neighbour of the single row-$2$ cell of $X$ and to $\Itwo$'s resting on $X$. An $\Itwo$ leads nowhere, as it is excluded only by occupancy and supports nothing. A non-$\pI$ piece of the first kind that can itself be excluded has a single row-$2$ cell next to that of $X$ and its row-$1$ cells on the far side; a piece that excludes it in turn reaches its other row-$2$ neighbour with row-$1$ cells beyond its three row-$1$ cells, so it has two or more row-$2$ cells (a $\pJ\dn$, $\pL\dn$ or $\Itwo$) and cannot be excluded. So the chains from $X$ have length at most three, and $X$ is forced to precede only $O(1)$ placements, of any type.

So under $\PermTwo$ a bucket cannot have an opener that precedes all its fillers, whatever their type, and a window construction without row clears before the end cannot prove hardness for every member of \Rd{ROT-REAS} at once. A uniform proof needs row clears during the play or a different source structure. This is an obstruction to a method, not a statement about the complexity.
\end{remark}

Concretely, the order lemma of Construction C (Lemma~\ref{lem:Corder}(b)) fails for a rotation model with a turn that takes the vertical $\pZ$ on $(2i+1,2),(2i+1,3),(2i+2,3),(2i+2,4)$, which falls there from the sky, straight onto the target of $\pZ_i$. Such a turn is allowed by conditions (1)--(4) of BDH, bounded displacement and the no-jump condition, and on $2$-row boards it meets no choke. We have not checked whether a model with such turns can satisfy the no-squeeze condition on boards of every height, that is, whether it can be a member of \Rd{ROT-REAS}. So it is not settled whether every member is $\NP$-hard on two rows; no member is known to be polynomial there.

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
\item \emph{The whole class.} Is $2$-row Tetris $\NP$-hard under every member of \Rd{ROT-REAS}, or is it polynomial under some member? By Remark~\ref{rem:perm}, a uniform hardness proof needs row clears during the play or a source structure other than buckets with windows. A polynomial algorithm under some member would show that ACD's conjecture fails for that member, unless $\PP=\NP$.
\item \emph{Other centres.} ACD's Classic Rotation System leaves the centres open. The order lemma of Theorem~\ref{thm:C} holds for any rotation model in which no turn ends on the target of $\pZ_i$ while both its neighbours are placed, or on the target of the $\pT$ while $\pZ_1$ is placed. Which choices of centres have this property?
\item \emph{Other readings.} All three theorems use partial lock out, entry from above the board with a free start orientation, and unbounded agility, as ACD's theorems do. The plays of Theorems~\ref{thm:A} and~\ref{thm:B} slide $\pI$'s along the tunnel without dropping; the play of Theorem~\ref{thm:C} shifts only the $\pT$'s, by one column at the floor. Which of the theorems survive a fixed spawn position, loss only when a piece locks wholly above the board, or a bound on the moves per row?
\item \emph{Columns.} The column threshold is unaffected: $c^*\in[3,7]$ under \Rd{ROT-INST} and \Rd{ROT-BOX}, $c^*\in[3,8]$ for the class, and $c^*\ge3$ under \Rd{ROT-SRS} \cite{pei26}.
\end{enumerate}

\appendix

\section{Computer checks}\label{app:checks}
\small

The proofs of Theorems~\ref{thm:A}--\ref{thm:C}, Proposition~\ref{prop:box} and Corollary~\ref{cor:thresholds} do not depend on computation; the checks below support them and the scope statements of Section~\ref{sec:scope}. They use two independent implementations of the model of Section~\ref{sec:model}, written separately, with \Rd{ROT-INST}, \Rd{ROT-BOX}, \Rd{ROT-SRS} (kick tables of \cite[Tables~1--2]{bdh26}) and the moves $\mv L$, $\mv R$, $\mv D$ alone, in which lock placements are computed by breadth-first search over piece states. Each check is a single process of seconds to a few minutes.

\paragraph{Theorem~\ref{thm:A}.} (i) The play of Lemma~\ref{lem:Acomp} for the yes-instance $T=4$, $(1,1,2,1,2,1)$ ($78$ columns, $27$ pieces) is legal under \Rd{ROT-INST} in both implementations; the $\pT$ clears both rows and the board is empty. (ii) The opener path of Figure~\ref{fig:A}(d), move by move; with $(3,1)$ filled, an enumeration of all \Rd{ROT-INST} states and moves finds no legal predecessor of the target, and with $(3,1)$ free only the $\mv{CW}$ from the vertical $\pS$ on $(2,2),(2,3),(3,1),(3,2)$. (iii) On the board with every bucket empty and with every bucket full, the only placement of any of the seven pieces that meets the T-lock is the $\pT\dn$. (iv) For $a=1,\dots,5$, the words over $\{\pS,\pI,\pO\}$ that fill $B(a)$ exactly, with each piece at a reachable lock placement, are $\pS\,\pI^a\,\pO\,\pO$ and $\pS\,\pI^{a+2}$; the second is the case of $a+2$ pieces $\pI$ excluded by counting in Lemma~\ref{lem:Atiling}(iv). Of all orders of the multiset $\{\pS,\pI^a,\pO,\pO\}$ ($12$, $30$ and $60$ orders for $a=1,2,3$), only $\pS\,\pI^a\,\pO\,\pO$ fills $B(a)$. (v) Exhaustive searches over all plays agree with a 3-Partition solver on $T=3$, $(1,1,1,1,1,1)$; $T=4$, $(1,1,1,1,2,2)$; $T=5$, $(1,1,1,2,2,3)$ (yes), and on $T=4$, $(1,1,1,1,1,3)$; $T=5$, $(1,1,1,1,2,4)$; $T=6$, $(1,1,1,3,3,3)$ (no); the second implementation agrees on twelve instances with $s=2$ and $s=3$, five of them no-instances, and its bucket-local placement sets agree with full-board ones on $5038$ boards from random plays.

\paragraph{Theorem~\ref{thm:B}.} (i) The play of Lemma~\ref{lem:Bcomp} for $T=4$, $(1,1,2,1,2,1)$ ($72$ columns, $21$ pieces) is legal under \Rd{ROT-SRS} and ends with an empty board. (ii) The kick tests of the $\pZ$ and of the $\pI$, test by test, as in Lemma~\ref{lem:Bcomp}; without the $\pZ$ the deepest $\pI$ is not reachable. (iii) On full boards, no reachable $\pI$ state meets the tunnel of an empty bucket, for $a=1,\dots,5$, with the neighbouring buckets empty or full; on buckets padded with filled columns, for $a=1,\dots,8$. (iv) For small $a$, $B'(a)$ has exactly one tiling by $\pZ$, $\pI$, $\pO$, and the only word over $\{\pZ,\pI,\pO\}$ that fills it exactly is $\pZ\,\pI^a\,\pO$ ($a=1,2,3$); of all orders of $\{\pZ,\pI^a,\pO\}$ ($6$, $12$, $20$, $30$ orders for $a=1,\dots,4$) only $\pZ\,\pI^a\,\pO$ fills it. (v) Exhaustive searches agree with a 3-Partition solver on $T=3$, $(1,1,1,1,1,1)$; $T=4$, $(1,1,1,1,2,2)$; $T=5$, $(1,1,1,2,2,3)$; $T=6$, $(1,2,3,1,2,3)$ (yes), and on $T=4$, $(1,1,1,1,1,3)$; $T=5$, $(1,1,1,1,2,4)$; $T=6$, $(1,1,1,3,3,3)$ (no); the second implementation, with full-board SRS reachability at every step, agrees on six instances with $s=2$, three of them no-instances.

\paragraph{Theorem~\ref{thm:C}.} (i) The play of Lemma~\ref{lem:Ccomp} for $T=4$, $(1,1,2,1,2,1)$ ($55$ columns, $21$ pieces) is legal with $\mv L$, $\mv R$, $\mv D$ alone and under \Rd{ROT-BOX} and \Rd{ROT-INST}, and ends with an empty board. Under each of these, only the $\pO$ meets the O-lock. (ii) Of all orders of $\{\pT,\pZ^a,\pJ\}$, only $\pT\,\pZ^a\,\pJ$ fills $B''(a)$, with $\mv L$, $\mv R$, $\mv D$ alone ($a=1,\dots,4$; $6$, $12$, $20$, $30$ orders) and under \Rd{ROT-BOX} and \Rd{ROT-INST} ($a=1,2,3$). (iii) An enumeration of predecessors on $B''(5)$, with the fixed cells of the board in place, the stated neighbours placed and all other cells unfilled, with $\mv L$, $\mv R$, $\mv D$ alone and under \Rd{ROT-INST}, finds none for $\pZ_3$ with $\pZ_2$ and $\pZ_4$ placed and none for the $\pT$ with $\pZ_1$ placed, and likewise none for the chain ends $\pZ_1$ and $\pZ_a$ with both neighbours placed ($a=1,2,4$); the second implementation confirms this on full boards for $a=1,\dots,5$, also under \Rd{ROT-BOX}, and finds each $\pZ_i$ target reachable when only one neighbour is placed. (iv) Exhaustive searches with $\mv L$, $\mv R$, $\mv D$ alone agree with a 3-Partition solver on the seven instances listed for Theorem~\ref{thm:B}; the second implementation agrees on nine instances with $\mv L$, $\mv R$, $\mv D$ alone, up to $s=3$, and on the first seven under \Rd{ROT-BOX} and \Rd{ROT-INST}. (v) $B''(a)$ has a unique tiling by $\pT$, $\pZ$, $\pJ$ for $a=1$; for $a=2,3$ the other tilings put three $\pT$'s into one bucket, as noted in Lemma~\ref{lem:Ctiling}.

\paragraph{Proposition~\ref{prop:box} and Section~\ref{sec:scope}.} \Rd{ROT-BOX} and the moves $\mv L$, $\mv R$, $\mv D$ give the same lock placements on $150$ random $2$-row boards with $5$ to $9$ columns, for all seven pieces ($1050$ pairs), and in the second implementation on $1400$ random pairs of a $2$-row board and a piece. Under \Rd{ROT-SRS}, the opener slot of $B(a)$ stays reachable with $(3,1)$ filled ($a=1,2,3$), and a horizontal $\pI$ reaches row $1$ under a row $2$ with an opening of width $1$, $2$ or $3$. Under \Rd{ROT-INST} and with $\mv L$, $\mv R$, $\mv D$ alone, no order of $\{\pZ,\pI^a,\pO\}$ fills $B'(a)$ ($a=1,2$). Under \Rd{ROT-SRS} the orders that fill $B''(a)$ are $\pJ\pT\pZ$, $\pT\pJ\pZ$, $\pT\pZ\pJ$ for $a=1$, eight orders for $a=2$ and fifteen for $a=3$.


\begingroup\small
\begin{thebibliography}{99}\setlength{\itemsep}{1.5pt}\setlength{\parskip}{0pt}

\bibitem{acd20} S.~Asif, M.~Coulombe, E.~D. Demaine, M.~L. Demaine, A.~Hesterberg, J.~Lynch, and M.~Singhal. Tetris is NP-hard even with $O(1)$ rows or columns. \emph{Journal of Information Processing} \textbf{28}, 942--958 (2020). \href{https://doi.org/10.2197/ipsjjip.28.942}{doi:10.2197/ipsjjip.28.942}; \href{https://arxiv.org/abs/2009.14336v1}{arXiv:2009.14336v1} (locators refer to this version).

\bibitem{bdh04} R.~Breukelaar, E.~D. Demaine, S.~Hohenberger, H.~J. Hoogeboom, W.~A. Kosters, and D.~Liben-Nowell. Tetris is hard, even to approximate. \emph{International Journal of Computational Geometry \& Applications} \textbf{14}(1--2), 41--68 (2004). \href{https://doi.org/10.1142/S0218195904001354}{doi:10.1142/S0218195904001354}.

\bibitem{gj79} M.~R. Garey and D.~S. Johnson. \emph{Computers and Intractability: A Guide to the Theory of NP-Completeness}. W.~H. Freeman and Company (1979).

\bibitem{iys26} T.~Ishibashi, R.~Yoshinaka, and A.~Shinohara. Tetris survival is hard with only O pieces. Preprint (2026). \href{https://arxiv.org/abs/2611.40718v1}{arXiv:2611.40718v1}.

\bibitem{bdh26} MIT Hardness Group, J.~Brunner, E.~D. Demaine, D.~Hendrickson, and J.~Li. Tetris is hard with just one piece type. In \emph{13th International Conference on Fun with Algorithms (FUN 2026)}, LIPIcs \textbf{366}, 32:1--32:22 (2026). \href{https://doi.org/10.4230/LIPIcs.FUN.2026.32}{doi:10.4230/LIPIcs.FUN.2026.32}; \href{https://arxiv.org/abs/2603.09958v1}{arXiv:2603.09958v1}.

\bibitem{mdh24} MIT Hardness Group, E.~D. Demaine, H.~Hall, and J.~Li. Tetris with few piece types. In \emph{12th International Conference on Fun with Algorithms (FUN 2024)}, LIPIcs \textbf{291}, 24:1--24:18 (2024). \href{https://doi.org/10.4230/LIPIcs.FUN.2024.24}{doi:10.4230/LIPIcs.FUN.2024.24}; \href{https://arxiv.org/abs/2404.10712v1}{arXiv:2404.10712v1}.

\bibitem{pei26} Y.~R. Pei. Tetris is NP-complete with three rows. Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.24710591}{doi:10.5281/zenodo.24710591}.

\end{thebibliography}
\endgroup
\end{document}